\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.82in,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{link}{RGB}{22,65,107}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Nonintegral indices of irreducible localized endomorphisms of Cuntz algebras},
 pdfauthor={Jincheng Wan and Jinsong Wu},
 pdfsubject={Operator algebras and subfactor theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathcal F}
\newcommand{\Oc}{\mathcal O}
\newcommand{\KMSM}{\mathcal M}
\newcommand{\KMSN}{\mathcal N}
\newcommand{\Rinf}{\mathcal R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Mat}{\mathrm M}
\newcommand{\sot}{\mathbin{\overline\otimes}}
\newcommand{\Imin}{I_{\min}}
\newcommand{\Jc}{I_{\rm c}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\KK}{\mathsf K}
\newcommand{\HH}{\mathsf H}
\newcommand{\T}{\mathcal T}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Indices of localized Cuntz endomorphisms]{Nonintegral indices of irreducible localized\\ endomorphisms of Cuntz algebras}
\author{Jincheng Wan}
\address{Jincheng Wan, Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{wanjc23@mails.tsinghua.edu.cn}
\author{Jinsong Wu}
\address{Jinsong Wu, Beijing Institute of Mathematical Sciences and Applications,
Beijing,~101408,~China}
\email{wjs@bimsa.cn}
\date{}
\begin{document}
\begin{abstract}
We construct an irreducible endomorphism of $\mathcal O_{486}$ localized at level two whose Jones index on the UHF core and minimal index in the KMS factor are both $\frac{27}{2}$. More generally, a spectral pair of cardinality $m$ in a finite abelian group of order $r$ gives index $\frac{r}{m}$ on $\mathcal O_{rm}$. The construction turns orthogonality of a Fourier submatrix into a finite formula for the conditional expectation. It disproves the integrality assertion in Question 6.2 of Aiello, Conti and Rossi. For the minimal index the rationality assertion also fails, already for a level-three permutation of $\mathcal O_2$. For arbitrary localized endomorphisms we give a finite matrix formula for both indices and prove that each has finite algebraic range at fixed rank and level. For monomial unitaries the core index is rational, independent of the phases, and integral when the core inclusion is irreducible. Any irrational core index would force one for an irreducible level-two example with algebraic entries.
\end{abstract}
\maketitle

\section{Introduction}

Let $s_1,\ldots,s_n$ be the canonical isometries of the Cuntz algebra $\Oc_n$, with $2\le n<\infty$. For $\ell\ge1$, the words $s_\mu=s_{\mu_1}\cdots s_{\mu_\ell}$ give matrix units $s_\mu s_\nu^*$ for the algebra $\F_n^\ell\simeq\Mat_{n^\ell}(\C)$. A unitary $u\in\F_n^\ell$ defines a \emph{localized endomorphism}
\[
                  \lambda_u(s_i)=u s_i,\qquad 1\le i\le n .
\]
The gauge action fixes the UHF algebra $\F_n=\overline{\bigcup_\ell\F_n^\ell}$. In the representation of the canonical KMS state $\omega$, write $M=\F_n''$ and $\KMSM=\Oc_n''$. We use the same symbol for $\lambda_u$ and its normal extension. The two indices under consideration are
\begin{equation}\label{eq:both}
  \Jc(u)=[M:\lambda_u(M)],\qquad
  \Imin(u)=\Ind_{\min}\bigl(\lambda_u(\KMSM)\subset\KMSM\bigr).
\end{equation}
The first is also the index of the $\omega$-preserving expectation in $\KMSM$. In general $\Imin(u)\le\Jc(u)$.

Aiello, Conti and Rossi \cite[Question~6.2, p.~120]{ACR} ask whether the index of a localized endomorphism is rational and whether irreducibility forces it to be an integer. They attribute the question to Longo. The distinction in \eqref{eq:both} matters for the first assertion. Our main example answers the second one for both indices at once.

\begin{theorem}\label{thm:main}
Let $G$ be a finite abelian group of order $r$. Suppose $S\subset G$ and $T\subset\widehat G$ have the same cardinality $m\ge1$ and the matrix
\[
                    m^{-\frac{1}{2}}[t(s)]_{s\in S,\,t\in T}
\]
is unitary. If $r\ge 2$, there is a unitary $u\in\F_{rm}^2$ such that
\[
    \lambda_u(M)'\cap\KMSM=\C\one,\qquad
    \Jc(u)=\Imin(u)=\frac{r}{m}.
\]
In particular, $n=486$ and index $\frac{27}{2}$ occur. The denominators of the indices of irreducible level-two examples are unbounded as $n$ varies.
\end{theorem}

A pair $(S,T)$ as in the theorem is a \emph{spectral pair}. If $S$ tiles $G$ by translations, then $m$ divides $r$. Counterexamples to this divisibility for spectral sets emerged in the study of Fuglede's conjecture \cite{Aten,FS,Tao}. The smallest example we use has six points in $\mathbb F_3^4$. We give its entire exponent matrix in Section~\ref{sec:six}.

The construction uses an auxiliary matrix algebra $\Mat_r$. At each step a copy of $\Mat_n$ is added to the core. The trace onto the present core misses some coefficients of $\Mat_r$, but the next copy recovers all the coefficients that will ever be visible. This gives the index as a normalized rank. Spectral orthogonality forces the required stabilization, and the translates of $S$ indexed by $G$ determine the rank.

\begin{theorem}\label{thm:sum}
There is a permutation unitary $v\in\F_2^3$ with
\[
                    \Imin(v)=3+2\sqrt2,\qquad \Jc(v)=6 .
\]
\end{theorem}

This is a direct consequence of a known index-two computation and additivity of statistical dimension. We include it to specify the scope of the rationality question. For the core index, Section~\ref{sec:reduce} reduces the general rationality problem to irreducible level-two examples with algebraic entries. The question in that class remains open here. Our next result applies also to reducible endomorphisms.

\begin{theorem}\label{thm:arith}
Fix $n$ and $\ell$. As $u$ ranges over the unitary group of $\F_n^\ell$, the pairs $(\Jc(u),\Imin(u))$ form a finite set of real algebraic pairs. Moreover, if $K_u$ is the field generated over $\Q$ by the products $u_{ij}\overline{u_{ab}}$ in the word basis, then
\[
                  \Jc(u)\in K_u\cap\overline{\Q}\cap\mathbb R .
\]
In particular $\Jc(u)$ is rational whenever $K_u$ contains no irrational real algebraic number. This includes every permutation unitary.
\end{theorem}

Longo \cite{Longo} and Conti and Pinzari \cite{CP} developed the finite-index theory used here. In particular, \cite[Corollary~6.6]{CP} gives arithmetic conclusions under hypotheses on a stabilized coefficient space and the expectation, while \cite[Theorem~7.4]{CP} gives an index formula in the extremal case. Conti and Szyma\'nski \cite{CS} computed the quadratic permutation examples on $\Oc_2$. Conti and Lechner \cite{CL} studied the additional constraints imposed by the Yang--Baxter equation. Our construction uses no braid relation. Section~\ref{sec:arithmetic} shows that a monomial unitary cannot produce the irreducible core example in Theorem~\ref{thm:main}. The proof of Theorem~\ref{thm:arith} uses the averaging idea of \cite[Section~7]{CP} and retains a positive matrix in place of a scalar. This gives both indices through finite linear algebra, also addressing the computational problem in \cite[Question~6.1]{ACR}.

\section*{Acknowledgements}
J.~Wu was supported by grants from the Beijing Institute of Mathematical Sciences
and Applications and by the National Natural Science Foundation of China
(Grant No.~12371124).

\section{A stationary model for the core}\label{sec:stationary}

Write $\Mat_b=\Mat_b(\C)$, let $\tau_b$ be its normalized trace, and use $\Tr_b$ for its ordinary trace. Put $F_j=\Mat_n^{\otimes j}$, with $F_0=\C$. We use the standard inclusions $a\mapsto a\otimes 1_n$.

\subsection{The two factor inclusions}
The gauge action is $\gamma_z(s_i)=zs_i$. Averaging it and applying the unique trace on $\F_n$ gives $\omega$. A localized endomorphism commutes with the gauge action and preserves $\omega$. It extends normally to the KMS factor, and its range is invariant under the modular group. Here $M$ is the hyperfinite $\mathrm{II}_1$ factor and $\KMSM$ is the hyperfinite $\mathrm{III}_{\frac{1}{n}}$ factor. The fixed points of the extended gauge action are $M$, and those in $\KMSN=\lambda_u(\KMSM)$ are $N=\lambda_u(M)$. We use the standard facts on these inclusions from \cite[Sections~2--3]{CP} and \cite[Section~2]{CL}. In particular the $\omega$-preserving expectation restricts to the trace-preserving expectation $E_N$, and its index is $\Jc(u)$ by \cite[Proposition~3.1]{CP}.

\begin{lemma}\label{lem:irred}
If $N'\cap M=\C\one$, then $N'\cap\KMSM=\C\one$. In this case $\Imin(u)=\Jc(u)$.
\end{lemma}
\begin{proof}
Each gauge Fourier coefficient $x_j$ of $x\in N'\cap\KMSM$ still commutes with $N$. Both $x_j^*x_j$ and $x_jx_j^*$ belong to $N'\cap M$. A nonzero $x_j$ is therefore a scalar multiple of a unitary. The KMS identity
\[
                  \omega(x_jx_j^*)=n^{-j}\omega(x_j^*x_j)
\]
forces $j=0$. Uniqueness of Fourier coefficients gives $x=x_0\in\C\one$. Now $\KMSN'\cap\KMSM=\C\one$, so the finite-index expectation is unique and hence minimal.
\end{proof}

\subsection{A chain of matrix algebras}
Let $r\ge 1$ and let $\theta\colon A=\Mat_r\to\Mat_n\otimes A$ be a unital $*$-homomorphism. Consider the increasing inclusions
\begin{equation}\label{eq:chain}
   F_j\otimes 1\subset B_j=F_j\otimes A,\qquad
   B_j\longrightarrow B_{j+1},\quad x\longmapsto(\id_{F_j}\otimes\theta)(x).
\end{equation}
We denote their tracial weak limits by $N\subset M$. Both are hyperfinite $\mathrm{II}_1$ factors, since each chain consists of full matrix algebras with compatible normalized traces and sizes tending to infinity. In these coordinates $N$ is the fixed infinite tensor product $\Rinf=\overline{\bigotimes}_{j\ge1}(\Mat_n,\tau_n)$, independently of $\theta$.

Every localized core inclusion has this form. Let $\varphi(x)=\sum_i s_i x s_i^*$, and set $u_0=1$ and $u_j=u\varphi(u)\cdots\varphi^{j-1}(u)$. As $s_i x=\varphi(x)s_i$, $\lambda_u$ acts on $\F_n^j$ by $\Ad u_j$. Take $r=n^{\ell-1}$ and
\begin{equation}\label{eq:theta-u}
       \theta_u(a)=u^*(a\otimes 1_n)u\in\Mat_n\otimes A .
\end{equation}
We split the same $\ell$ tensor positions after $\ell-1$ positions on the input and after one position on the output. The maps $x\mapsto u_jxu_j^*$ identify $B_j$ with $\F_n^{j+\ell-1}$ and $F_j\otimes 1$ with $\lambda_u(\F_n^j)$. Compatibility follows by cancelling the last factor $\varphi^j(u)$ in $u_{j+1}$ against \eqref{eq:theta-u}.

\subsection{Expectations and a rank formula}
Define $\theta_0=\id_A$, $\theta_{j+1}=(\id_{F_j}\otimes\theta)\theta_j$ and
\[
  \Phi_j=(\id_{F_j}\otimes\tau_r)\theta_j,\qquad
  \Phi=\Phi_1,\qquad \Psi=(\tau_n\otimes\id_A)\theta.
\]
Here $\Phi_j(a)$ is the expectation of $a\in B_0$ onto $F_j$. Thus $\Phi_j(a)$ converges in $L^2(\Rinf)$ to $\Phi_\infty(a)=E_N(a)$. By first taking expectations onto $F_{j+b}$ and then letting $b$ tend to infinity we get
\begin{equation}\label{eq:tail}
 E_N|_{B_j}=\id_{F_j}\otimes\Phi_\infty
 \quad\text{in }N=F_j\sot\Rinf .
\end{equation}

\begin{lemma}\label{lem:rank}
For matrix units $e_{ab}$ of $A$, put $J_\infty=[\Phi_\infty(e_{ab})]_{a,b=1}^r$. Then
\begin{equation}\label{eq:rank}
 [M:N]=r\,(\Tr_r\otimes\tau_N)(\supp J_\infty)\le r^2 .
\end{equation}
If $(\id_{\Mat_n}\otimes\Phi)\theta(a)=\Phi(a)\otimes1_n$ for all $a$, then $\Phi_\infty=\Phi$ on the first site and
\begin{equation}\label{eq:finite-rank}
                 [M:N]=\frac{r}{n}\,\rank [\Phi(e_{ab})]_{a,b=1}^r .
\end{equation}
If $\Psi^b(a)\to\tau_r(a)1_r$ for every $a$, the inclusion is irreducible.
\end{lemma}
\begin{proof}
Let $e_{ab}^{(j)}=1_{F_j}\otimes e_{ab}$ in $B_j$. The closed right $N$-module $\overline{\Span(B_jN)}^{\,\|\cdot\|_2}$ is generated by these $r^2$ elements. By \eqref{eq:tail} its Gram matrix has entries
\[
       E_N\bigl((e_{ab}^{(j)})^*e_{cd}^{(j)}\bigr)
                 =\delta_{ac}\,1_{F_j}\otimes\Phi_\infty(e_{bd}).
\]
The dimension of this module is the trace of the support of the Gram matrix, by polar decomposition of the map $(\xi_{ab})\mapsto\sum e_{ab}^{(j)}\xi_{ab}$ from $L^2(N)^{r^2}$. This is the right side of \eqref{eq:rank}, independently of $j$. The modules increase and have dense union in $L^2(M)$, giving \eqref{eq:rank} by the definition of Jones index \cite{Jones}. Under the stated identity, the recursion $\Phi_{b+1}=(\id_{\Mat_n}\otimes\Phi_b)\theta$ gives $\Phi_b(a)=\Phi(a)\otimes1_{F_{b-1}}$ for $b\ge1$. The normalized trace on the first site gives \eqref{eq:finite-rank}.

Finally, averaging $x\in B_j$ over conjugation by the unitary group of $F_{j+b}$ gives the element with last component $\Psi^b((\tau_{F_j}\otimes\id_A)x)$ and identity elsewhere. These averages converge in $L^2$ to $\tau_M(x)1$ under the hypothesis on $\Psi$. They are contractions and fix $N'\cap M$ pointwise, so density proves irreducibility.
\end{proof}

\section{The spectral-pair construction}\label{sec:construction}

Write $G$ and $\widehat G$ additively, so that $(y+t)(b)=y(b)t(b)$. Let $(S,T)$ satisfy the hypotheses of Theorem~\ref{thm:main}. Put $n=rm$, $\HH=\ell^2(G)$, and $\KK=\HH\otimes\C^m$. Let
\[
                     f_y=r^{-\frac{1}{2}}\sum_{z\in G}y(z)\ket z
                      \quad (y\in\widehat G).
\]
Index the standard basis of $\KK$ in two ways, by $(t,y)\in T\times\widehat G$ on the input and by $(x,j)$ with $j\in x-S$ on the output. Any fixed enumerations suffice. Define $U\colon\HH\otimes\KK\to\KK\otimes\HH$ by
\begin{equation}\label{eq:U}
 U(\ket x\otimes\ket{t,y})=
 \frac{1}{\sqrt{m}}\sum_{j\in x-S}(y+t)(j)\,\ket{x,j}\otimes f_y .
\end{equation}
For fixed $x,y$, substituting $j=x-s$ gives the conjugate spectral matrix up to diagonal unitaries. Different pairs $(x,y)$ have orthogonal output spaces. Thus $U$ is unitary. Set
\[
                        \theta(a)=U(a\otimes 1_n)U^* .
\]

\subsection{Two orthogonality calculations}
Define $L_b\ket z=\ket{z-b}$ and $c_b=m^{-1}\sum_{t\in T}t(b)$. Expanding \eqref{eq:U} and using $L_b f_y=y(b)f_y$ gives
\begin{equation}\label{eq:exp}
 \theta(e_{xx'})=
 \sum_{\substack{j\in x-S\\ j'\in x'-S}}
 \ket{x,j}\bra{x',j'}\otimes c_{j-j'}L_{j-j'} .
\end{equation}
The partial trace on the first factor requires $x=x'$ and $j=j'$, leaving $m$ terms. The partial trace on the second factor kills every nonidentity translation. Consequently
\begin{equation}\label{eq:traces}
 \Psi(a)=\tau_r(a)1_r,\qquad
 \Phi(e_{xx'})=\sum_{j\in(x-S)\cap(x'-S)}\ket{x,j}\bra{x',j}.
\end{equation}
We claim that
\begin{equation}\label{eq:delay}
                 (\id_{\Mat_n}\otimes\Phi)\theta(a)=\Phi(a)\otimes1_n .
\end{equation}
Indeed, write $b=j-j'$ in \eqref{eq:exp}. When $b\in(S-S)\setminus\{0\}$, orthogonality of the rows of the spectral matrix gives $c_b=0$. When $b\notin S-S$, every matrix unit $e_{z-b,z}$ in $L_b$ is killed by $\Phi$, since an equality $z-b-s=z-s'$ would give $b=s'-s$. Only $b=0$ survives, proving \eqref{eq:delay}.

For each $j\in G$ put
\[
                 b_j=\sum_{x\in j+S}\ket x\otimes\ket{x,j}.
\]
By \eqref{eq:traces} the Choi matrix $J=[\Phi(e_{xx'})]$ is $\sum_{j\in G}b_jb_j^*$. The vectors are orthogonal and have squared norm $m$. In particular $J^2=mJ$ and $\rank J=r$. Lemma~\ref{lem:rank} now gives
\begin{equation}\label{eq:index}
                  N'\cap M=\C\one,\qquad [M:N]=\frac{r^2}{n}=\frac{r}{m} .
\end{equation}
There is also an explicit right Parseval frame, meaning elements $v_i$ satisfying $x=\sum_i v_i E_N(v_i^*x)$ for $x\in M$. Take $v_{ab}=m^{-\frac{1}{2}}e_{ab}$ in $B_0$. Their Gram matrix is a projection by $J^2=mJ$, and their right span is dense by the proof of Lemma~\ref{lem:rank}. The synthesis map is therefore a coisometry. This gives the frame identity and the check $\sum_{a,b}v_{ab}v_{ab}^*=\frac{r}{m}\,1$.

\subsection{Realization at level two}\label{sec:realize}
We must put the smaller auxiliary algebra $\Mat_r$ into a site of size $n$. Choose a basis identification $b\colon\KK\to\C^m\otimes\HH$, and regard $V=1_\HH\otimes b$ as a unitary from $\HH\otimes\KK$ to $\KK\otimes\HH$ by associativity. Then
\begin{equation}\label{eq:u}
            W=VU^*\in\mathcal U(\KK\otimes\HH),\qquad
            u=W\otimes1_m\in\mathcal U(\KK\otimes\KK).
\end{equation}
The second copy of $\KK$ is split as $\HH\otimes\C^m$. Our choice of $V$ ensures that
\begin{equation}\label{eq:compat}
         u(\theta(a)\otimes1_m)u^*=(a\otimes1_m)\otimes1_n .
\end{equation}
For $x\in B_j$ set $\iota_j(x)=u_j(x\otimes1_m)u_j^*$ in $\F_n^{j+1}$. Equation \eqref{eq:compat} gives $\iota_{j+1}(\id_{F_j}\otimes\theta)=\iota_j$, where the right side is included in the next stage. Moreover $u_j$ lies in $F_j\otimes\Mat_r\otimes1_m$, since the last factor of the product acts trivially on the final $\C^m$. Hence
\[
 \iota_j(B_j)=F_j\otimes\Mat_r\otimes1_m,\qquad
 \iota_j(F_j\otimes1)=\lambda_u(\F_n^j).
\]
The first algebras exhaust the UHF core because each contains $\F_n^j$. This identifies \eqref{eq:index} with the desired inclusion. Lemma~\ref{lem:irred} proves the assertion about the KMS factor.

\subsection{Six points and unbounded denominators}\label{sec:six}
Identify $\widehat G$ with $G=\mathbb F_3^4$ by
\[
                  t(x)=\exp\!\left(\frac{2\pi\mathrm i\,t\cdot x}{3}\right).
\]
Consider the sets
\begin{align*}
 S&=\{(a^2,a,a,-1):a\in\mathbb F_3\}
       \cup\{(-a^2,-a,a,1):a\in\mathbb F_3\},\\
 T&=\{(0,2b,0,b^2):b\in\mathbb F_3\}
       \cup\{(1,0,2b,-b^2):b\in\mathbb F_3\}.
\end{align*}
These are the sets following \cite[Proposition~3.1]{FS} with nonsquare $-1$ and parameter $\alpha=0$. Listing each parameter in the order $0,1,2$, we get
\begin{equation}\label{eq:six}
 [t\cdot s]_{t\in T,\,s\in S}=
 \begin{pmatrix}
 0&0&0&0&0&0\\
 2&1&0&1&2&0\\
 2&0&1&1&0&2\\
 0&1&1&0&2&2\\
 1&1&0&2&0&2\\
 1&0&1&2&2&0
 \end{pmatrix}.
\end{equation}
Each difference of two distinct rows contains each residue twice, giving orthogonality. Thus $r=81$, $m=6$, $n=486$ and the index is $\frac{81}{6}=\frac{27}{2}$. Cartesian powers of this pair have tensor product spectral matrices. The $q$-th power gives an irreducible example on $\Oc_{486^q}$ of index $\frac{27^q}{2^q}$, in lowest terms. This completes the proof of Theorem~\ref{thm:main}. More generally, \cite[Theorem~1.1 and Proposition~3.1]{FS} give pairs of size $2p$ in $\mathbb F_p^4$ for every odd prime $p$, hence index $\frac{p^3}{2}$ on $\Oc_{2p^5}$.

\subsection{The stabilized coefficient space}
The example illustrates the algebra hypothesis in \cite[Corollary~6.6]{CP}. For a subspace $D\subset\Mat_n$ let $C(D)$ be the span of the matrix entries on the first tensor factor of $u^*(D\otimes 1_n)u$, viewed as matrices on the second factor. Thus $\Xi=\bigcap_{q\ge1} C^q(\Mat_n)$ is the space used in \cite[Section~6]{CP}. Identify $A$ with $A\otimes1_m\subset\Mat_n$. In the present construction,
\begin{equation}\label{eq:Xi}
                  \Xi=\Span\{L_b:c_b\ne0\}\subset A .
\end{equation}
Indeed $C(\Mat_n)\subset A$ by \eqref{eq:u}, and $C(A)$ equals the right side of \eqref{eq:Xi} by \eqref{eq:compat} and \eqref{eq:exp}. For $c_b\ne0$, the coefficient of $\ket{z-b,z-b-s}\bra{z,z-s}$ in $\theta(L_b)$ is $c_{-b}L_{-b}$ for any $s\in S$. As $c_{-b}=\overline{c_b}$, the indicated span is stable under $C$ with equality. This proves \eqref{eq:Xi}. In \eqref{eq:six}, $c_b$ and $c_{b'}$ are nonzero for $b=(0,0,1,0)$ and $b'=(0,0,1,1)$, but $c_{b-b'}=0$. The translations are linearly independent, so $\Xi$ is not an algebra.

\section{Rationality and the choice of expectation}\label{sec:sum}

We recall how a localized direct sum separates the two indices. For localized endomorphisms $\rho_i=\lambda_{u_i}$ of the same $\Oc_n$, take a common level $\ell$ for the $u_i$. Define
\[
             \sigma(x)=\sum_{i=1}^n s_i\rho_i(x)s_i^*,
       \qquad v=\sum_{j=1}^n\sigma(s_j)s_j^* .
\]
The Cuntz relations give $v$ unitary and $\sigma=\lambda_v$. More explicitly,
\begin{equation}\label{eq:permsum}
        v=\left(\sum_{i=1}^n s_i u_i s_i^*\right)
               \left(\sum_{a,b=1}^n s_{ab}s_{ba}^*\right)
      \in\F_n^{\max\{\ell+1,2\}} .
\end{equation}
Here $s_{ab}=s_as_b$. The last factor swaps the first two letters. In particular $v$ is a permutation if all the $u_i$ are permutations.

\begin{prop}\label{prop:sum}
The indices of this direct sum are
\[
   \Imin(v)=\left(\sum_{i=1}^n\sqrt{\Imin(u_i)}\right)^2,
    \qquad
   \Jc(v)=n\sum_{i=1}^n\Jc(u_i).
\]
\end{prop}
\begin{proof}
In the type III factor, $\sigma$ is the sector direct sum of the $\rho_i$. The first formula follows from additivity of statistical dimension, which is the square root of the minimal index \cite{LongoII,LR}. For the second, the isomorphism
\[
             M\longrightarrow\Mat_n(M),\qquad
                  x\longmapsto [s_a^*xs_b]_{a,b}
\]
preserves normalized trace and takes $\sigma(x)$ to $\operatorname{diag}(\rho_i(x))$. The entry in position $(a,i)$ of $L^2(\Mat_n(M))$ is a copy of $L^2(M)$ with right action through $\rho_i$. It has right dimension $\Jc(u_i)$, and each column has $n$ entries.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
Let $\rho_1=\id$ on $\Oc_2$ and let $\rho_2$ be the endomorphism induced by interchanging $11$ and $12$ and fixing $21,22$. Both indices of $\rho_2$ are $2$ by \cite[Section~2, computation of $\rho_{12}$]{CS}. Explicitly $\rho_2(s_1)=s_{12}s_1^*+s_{11}s_2^*$ and $\rho_2(s_2)=s_2$. In lexicographic order on the eight words of length three, \eqref{eq:permsum} gives the permutation with successive images $(1,2,6,5,3,4,7,8)$. Proposition~\ref{prop:sum} gives $(1+\sqrt2)^2$ and $2(1+2)$, respectively.
\end{proof}

Taking instead one copy of the endomorphism in Section~\ref{sec:six} and $485$ copies of the identity on $\Oc_{486}$ gives the minimal index $\left(485+\sqrt{\frac{27}{2}}\right)^2$ and core index $486\left(485+\frac{27}{2}\right)$. In either example the range projections $s_i s_i^*$ exhibit reducibility. Thus the irrationality here comes from adding statistical dimensions of distinct summands.

\section{A finite matrix formula for both indices}\label{sec:formula}

We return to \eqref{eq:chain}. We first compute the Jones index for arbitrary $\theta$. For the minimal index we specialize to \eqref{eq:theta-u}. All trace Hilbert spaces below use normalized traces. In particular the adjoint of a map between matrix spaces uses these inner products.

\subsection{Averaging the Jones projection}
Let $e_N$ be the Jones projection on $L^2(M)$, $M_1=\langle M,e_N\rangle$ the basic construction, and $\tau_1$ its normalized trace. These are finite-index inclusions by \eqref{eq:rank}. Write $D=[M:N]$. For $a\in M$ denote right multiplication on $L^2(M)$ by $R_a$. We use the basic construction identities
\[
 e_Nxe_N=E_N(x)e_N,\quad \tau_1(xe_N)=D^{-1}\tau_M(x)
 \quad(x\in M),\qquad
 M'\cap M_1=\{R_a:a\in N'\cap M\}
\]
from \cite{Jones,PP}.

\begin{lemma}\label{lem:h}
There exists an invertible positive $h\in A\cap N'$ such that for every $j\ge0$,
\begin{equation}\label{eq:h}
            T_j:=\sum_{a,b=1}^r e_{ab}^{(j)}e_N e_{ba}^{(j)}=R_h .
\end{equation}
Moreover, with $Q=\Phi_\infty^*\Phi_\infty$ on $L^2(A)$,
\begin{equation}\label{eq:hformula}
                 h=\sum_{a,b=1}^r e_{ab}Q(e_{ba}).
\end{equation}
\end{lemma}
\begin{proof}
Since $e_N$ commutes with $F_j$, the Haar average of $e_N$ under conjugation by the unitaries of $B_j$ equals $\frac{T_j}{r}$. This is its orthogonal projection in $L^2(M_1,\tau_1)$ onto the commutant of $B_j$ in $M_1$. With $\|\cdot\|_{2,1}$ denoting that norm, we get
\begin{align*}
 \left\|\frac{T_j}{r}\right\|_{2,1}^2
 &=\tau_1\!\left(\frac{e_N T_j}{r}\right)
   =\frac{1}{rD}\sum_{a,b}\|E_N(e_{ab}^{(j)})\|_2^2\\
 &=\frac{1}{rD}\sum_{a,b}\|\Phi_\infty(e_{ab})\|_2^2 .
\end{align*}
These projections of a fixed vector onto nested decreasing subspaces have the same norm. Pythagoras gives $T_j=T_0$ for every $j$. The union of $B_j$ generates $M$, so $T_0\in M'\cap M_1$. Thus $T_0=R_h$ with $h\ge0$ in $N'\cap M$. Its range is dense by the Gram argument in Lemma~\ref{lem:rank}, since $T_0$ is the synthesis map times its adjoint. The relative commutant is finite dimensional, so $h$ is invertible.

To see that $h$ belongs to $A$, apply \eqref{eq:h} to the trace vector. Formula \eqref{eq:tail} identifies $h=\sum_{a,b}e_{ab}^{(j)}E_N(e_{ba}^{(j)})$ with $1_{F_j}\otimes h$ under the tail decomposition $M=F_j\sot M$ obtained by splitting off $j$ sites in \eqref{eq:chain}. Therefore $E_{B_j}h$ identifies with $1_{F_j}\otimes E_A h$. Its $L^2$-norm is constant in $j$, and $E_{B_j}h\to h$ in $L^2$. It follows that $h=E_A h$. Finally $E_A E_N|_A=\Phi_\infty^*\Phi_\infty$ by the defining inner product identity. Applying $E_A$ to the formula for $h$ at $j=0$ proves \eqref{eq:hformula}.
\end{proof}

\begin{prop}\label{prop:formula}
The matrix in Lemma~\ref{lem:h} gives
\begin{equation}\label{eq:twoformulas}
             [M:N]=r\,\tau_r(h^{-1}),\qquad
             \Imin(u)=r\,\tau_r(h^{-\frac{1}{2}})^2
\end{equation}
where the second equality is for $\theta=\theta_u$ as in \eqref{eq:theta-u}.
\end{prop}
\begin{proof}
The elements $v_{ab}=e_{ab}h^{-\frac{1}{2}}$ are a right Parseval frame for $E_N$. Indeed their synthesis map is the original synthesis map followed by $R_{h^{-\frac{1}{2}}}$, which is right $N$-linear. Equation \eqref{eq:h} says that the new map times its adjoint is the identity. Taking the trace of the Gram projection yields
\[
              D=\sum_{a,b}\tau_M(v_{ab}^*v_{ab})=r\,\tau_r(h^{-1}).
\]

We detail the minimization because it affects rationality. Every faithful normal conditional expectation $G\colon M\to N$ has the form
\[
           G(x)=E_N(f^{\frac{1}{2}}x f^{\frac{1}{2}}),\qquad
           f\in N'\cap M,\quad f>0,\quad \tau_M(f)=1 .
\]
Indeed the trace density of $\tau_N\circ G$ is affiliated with $N'\cap M$ by $N$-centrality. This algebra is finite dimensional, hence the density is bounded and invertible. Pairing against $N$ gives the asserted formula, and conversely every such density gives an expectation.

The family $w_{ab}=v_{ab} f^{-\frac{1}{2}}$ is a right frame for $G$. In fact $G(w_{ab}^*x)=E_N(v_{ab}^*x f^{\frac{1}{2}})$, and $f^{-\frac{1}{2}}$ commutes with these coefficients. By the finite basis formula for the index \cite{Kosaki,Watatani}, $\sum w_{ab}w_{ab}^*=\Ind(G)1$. Equivalently, this follows by applying the dual operator-valued weight to the frame identity $\sum w_{ab}e_G w_{ab}^*=1$ in the basic construction for $G$. Taking the trace gives
\[
                 \Ind(G)=r\,\tau_M(h^{-1}f^{-1})
                    \ \ge\ r\,\tau_M(h^{-\frac{1}{2}})^2 .
\]
Here we used Cauchy--Schwarz on $f^{\frac{1}{2}}$ and $f^{-\frac{1}{2}}h^{-\frac{1}{2}}$. Equality holds for
\[
                  f=\frac{h^{-\frac{1}{2}}}{\tau_M(h^{-\frac{1}{2}})} .
\]
This computes the minimum on the core.
For $\theta_u$, let $\mathcal E$ be the minimal expectation in the KMS factor. Its restriction $G$ to the core is minimal by \cite[Lemma~7.1]{CP}. To see equality of the indices, take a homogeneous $x\in\KMSM$ of degree $k$. Choose elements $y_i\in\KMSN$ of degree $k$ with $\sum_i y_i^*y_i=1$. For $k\ge0$ take the image of a single word of length $k$, and for $k<0$ take the images of the adjoints of all words of length $-k$. Since $xy_i^*\in M$, the core frame gives
\[
      x=\sum_{a,b,i}w_{ab}\mathcal E(w_{ab}^*x y_i^*)y_i
        =\sum_{a,b}w_{ab}\mathcal E(w_{ab}^*x).
\]
Normality extends this identity from the span of homogeneous elements to $\KMSM$. The same basis formula gives $\Ind(\mathcal E)=\Ind(G)$, as required.
\end{proof}

\subsection{Computing the matrix by a linear system}
Regard $\theta$ as an isometry $V_\theta\colon L^2(A)\to L^2(\Mat_n)\otimes L^2(A)$. Let $P$ be the orthogonal projection onto the scalar matrices in $L^2(A)$. Define a unital completely positive map on the endomorphisms of the $r^2$-dimensional Hilbert space $L^2(A)$ by
\begin{equation}\label{eq:T}
           \T(X)=V_\theta^*(1\otimes X)V_\theta.
\end{equation}
The recursion for $\Phi_j$ gives
\begin{equation}\label{eq:Q}
   Q_j:=\Phi_j^*\Phi_j=\T^j(P),\qquad
   Q=\lim_{j\to\infty}Q_j .
\end{equation}
The limit exists in matrix norm because $\Phi_j$ are successive orthogonal projections of $\Phi_\infty$ onto the finite sites, with finite-dimensional domain. In particular $0\le Q_j\le Q_{j+1}\le1$.

\begin{lemma}\label{lem:transfer}
The matrix $Q$ is the unique solution of
\begin{equation}\label{eq:linear}
      (1-\T)Q=0,\qquad P-Q\in\operatorname{ran}(1-\T).
\end{equation}
For each $\theta$ there exist constants $C<\infty$ and $0<q<1$ such that
\begin{equation}\label{eq:decay}
   \|\Phi_\infty(a)-\Phi_j(a)\|_2\le C q^j\|a\|_2\qquad (a\in A).
\end{equation}
\end{lemma}
\begin{proof}
The powers of $\T$ are bounded in operator norm, so
\[
  \operatorname{End}(L^2(A))=\ker(1-\T)\oplus\operatorname{ran}(1-\T).
\]
Indeed a nontrivial Jordan block at $1$ would violate boundedness. We have $\T Q=Q$, and $P-\T^jP$ is in the range of $1-\T$, which is closed. This proves \eqref{eq:linear}. Since $\T^j(P-Q)\to0$, only generalized eigenspaces with eigenvalue of modulus less than one contribute to $P-Q$. Jordan form gives $\|Q-Q_j\|\le C^2 q^{2j}$ for suitable $C,q$ depending on $\theta$. Now use
\[
  \|\Phi_\infty(a)-\Phi_j(a)\|_2^2
          =\ip{a}{(Q-Q_j)a}_{L^2(A)} .
\]
\end{proof}

For $\theta=\theta_u$, the entries of $\T$ in matrix-unit coordinates belong to $K_u$. Indeed the entries of $V_\theta$ are sums of products $u_{ij}\overline{u_{ab}}$. The field is closed under conjugation, and the trace inner products contribute only rational factors. Writing $P-Q=(1-\T)Y$ makes \eqref{eq:linear} a consistent linear system over $K_u$ with a uniquely determined $Q$. Gaussian elimination, \eqref{eq:hformula} and \eqref{eq:twoformulas} give
\begin{equation}\label{eq:field}
                     \Jc(u)\in K_u\cap\mathbb R .
\end{equation}
In the irreducible case $h$ is scalar. Taking the normalized trace in \eqref{eq:hformula} then gives the simpler expression
\[
              [M:N]=\frac{r^2}{\operatorname{Tr}_{L^2(A)}Q}.
\]
Indeed $\{\sqrt r\,e_{ab}\}$ is an orthonormal basis of $L^2(A)$.

\begin{remark}\label{rem:check}
The two indices of Theorem~\ref{thm:sum} can also be read directly from the linear system. For its permutation $v$ we have $r=4$. Write $X\in\Mat_4$ in $2$-by-$2$ blocks and let $\Delta$ retain the diagonal of a $2$-by-$2$ matrix. The permutation in Section~\ref{sec:sum} gives
\[
 \Phi(X)=\frac{1}{2}(X_{11}+\Delta X_{22}),\qquad
 \Phi^*(Y)=\operatorname{diag}(Y,\Delta Y).
\]
Indeed $v$ swaps the first two letters and then flips the third exactly when the new first two letters are $21$. In $\theta_v(X)$ the terms off the diagonal of the second letter vanish under $\id\otimes\Phi$. On the diagonal of that letter, the only third-letter matrices are the identity and the flip, and $\Delta$ kills the flip. Thus $(\id\otimes\Phi)\theta_v(X)=\Phi(X)\otimes1_2$. In \eqref{eq:hformula} we may take $Q=\Phi^*\Phi$, which gives $h=\operatorname{diag}\left(1,1,\frac{1}{2},\frac{1}{2}\right)$. Formula \eqref{eq:twoformulas} recovers $6$ and $(1+\sqrt2)^2$.
\end{remark}

\section{Finiteness at fixed rank and level}\label{sec:finite}

The field in \eqref{eq:field} can contain transcendental numbers. To prove algebraicity we vary $u$ while keeping $n,\ell$ fixed. The infinite tensor product $\Rinf$ in \eqref{eq:tail} gives a common space in which we can compare Gram projections belonging to different core inclusions.

\begin{lemma}\label{lem:atom}
If $p\in A$ is a nonzero spectral projection of $h$ for a single eigenvalue $t$ and $b=\rank p$, there is a projection $P_{u,t}\in\Mat_{r^2}(\Rinf)$ of trace $\frac{b}{t}$ with respect to $\Tr_{r^2}\otimes\tau_N$. Its entries are
\begin{equation}\label{eq:atom}
       (P_{u,t})_{(a,i),(c,j)}
          =\delta_{ac}\,t^{-1}\Phi_\infty(p e_{ij}p).
\end{equation}
\end{lemma}
\begin{proof}
Let $V$ be the coisometry from the Parseval frame $v_{ai}$ in Proposition~\ref{prop:formula}. As $p$ commutes with $N$, the operator $V^*R_pV$ is a projection in the indicated matrix algebra. Its entries are the Gram coefficients of $v_{ai}p=t^{-\frac{1}{2}}e_{ai}p$, which gives \eqref{eq:atom}. Its trace equals
\[
     \sum_{a,i}\tau_M(p v_{ai}^*v_{ai}p)=\frac{r\,\tau_r(p)}{t}=\frac{b}{t} .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arith}]
We prove that the union of the spectra of $h(u)$ is finite and consists of algebraic numbers. The graph of $u\mapsto h(u)$ is semialgebraic over $\Q$ in real and imaginary coordinates. Indeed unitarity, \eqref{eq:theta-u}, \eqref{eq:T}, \eqref{eq:linear} with auxiliary variable $Y$, and \eqref{eq:hformula} are polynomial conditions with rational coefficients. The auxiliary variables can be eliminated by the Tarski--Seidenberg theorem \cite{BCR}. Thus the set of possible eigenvalues is semialgebraic over $\Q$. Such a subset of the real line is a finite union of points and intervals, with finite endpoints algebraic.

Suppose the set contains an open interval. The condition that $p$ is the orthogonal projection onto $\ker(h-t1)$ is semialgebraic, using $p^2=p=p^*$, $hp=tp$ and the rank condition. By semialgebraic choice and piecewise smoothness \cite{BCR}, on a smaller open interval we may choose $u(t)$ and $p(t)$ of class $C^1$ with the required property. After restriction to a compact subinterval $I$ of positive length in $(0,\infty)$, both functions are Lipschitz and $b=\rank p(t)$ is constant.

Let $P(t)$ be the projection in \eqref{eq:atom}. Write $P_j(t)$ for the matrix obtained by replacing $\Phi_\infty$ there by $\Phi_j$, included in the first $j$ sites of $\Rinf$. We use the $2$-norm corresponding to $\operatorname{tr}_*=\Tr_{r^2}\otimes\tau_N$. There is a constant $L$ independent of $j$ such that
\begin{equation}\label{eq:lipschitz}
        \|P_j(t)-P_j(s)\|_{2,*}\le L(j+1)|t-s|
                          \qquad(s,t\in I).
\end{equation}
To see this, $\theta_{u(t)}$ is Lipschitz in $t$ as a map between the trace Hilbert spaces. The $j$-fold iterate defining $\theta_j$ is a product of $j$ isometries, with identities on the earlier sites. Telescoping the difference of two products gives an upper bound $L_0j|t-s|$. Partial trace is a contraction, and the inputs $t^{-1}p(t)e_{ab}p(t)$ are bounded and Lipschitz. This proves \eqref{eq:lipschitz}.

For each $t$ the errors $\|P(t)-P_j(t)\|_{2,*}$ decay exponentially by Lemma~\ref{lem:transfer}. We need no uniform spectral gap. The sets
\[
   I_a=\left\{t\in I:\ \|P(t)-P_j(t)\|_{2,*}\le a\left(1-\frac{1}{a}\right)^j
                               \text{ for all } j\ge0\right\},
             \qquad a=2,3,\ldots ,
\]
cover $I$. Some $I_a$ has distinct points arbitrarily close together. Fix this $a$ and take $s,t\in I_a$ with $\delta=|t-s|$ small. Choosing $j$ of order $\log\frac{1}{\delta}$ so that $\left(1-\frac{1}{a}\right)^j\le\delta$ gives
\begin{equation}\label{eq:modulus}
                \|P(t)-P(s)\|_{2,*}
                   \le C_a\,\delta\left(1+\log\frac{1}{\delta}\right).
\end{equation}
For projections $P_1,P_2$ in any finite tracial algebra,
\[
 |\operatorname{tr}_*(P_1)-\operatorname{tr}_*(P_2)|
 \le\|P_1-P_2\|_{2,*}^2 ,
\]
because $\operatorname{tr}_*(P_1P_2)$ is at most either trace. Applying this to \eqref{eq:modulus} and using Lemma~\ref{lem:atom} yields
\[
       \frac{b\delta}{st}
         =\left|\frac{b}{t}-\frac{b}{s}\right|
         \le C_a^2\,\delta^2\left(1+\log\frac{1}{\delta}\right)^2 .
\]
The left side is bounded below by a positive constant times $\delta$, a contradiction as $\delta\downarrow0$ along such pairs.

Hence only finitely many algebraic eigenvalues occur. Their multiplicities are integers bounded by $r$. Both indices in \eqref{eq:twoformulas} therefore have finite algebraic range. Equation \eqref{eq:field} finishes the proof.
\end{proof}

\section{Monomial unitaries and cyclotomic coefficients}\label{sec:arithmetic}

\begin{prop}\label{prop:phases}
Let $u$ be a monomial unitary in $\F_n^\ell$, and let $w$ be the permutation matrix obtained by replacing each nonzero entry by $1$. Then $\Jc(u)=\Jc(w)\in\Q$.
\end{prop}
\begin{proof}
Write $C\subset M$ for the diagonal maximal abelian subalgebra, the weak closure of the finite word diagonals. Set $N=\lambda_u(M)$, $B=\lambda_u(C)$ and $P=N\vee C$. At each finite level, $u_j$ is monomial and its underlying permutation is $w_j$. Therefore $B=\lambda_w(C)\subset C$. The images under $\lambda_u$ and $\lambda_w$ of each finite permutation matrix differ by left multiplication by a diagonal unitary. Since the diagonal and finite permutations generate $M$, we have $P=\lambda_w(M)\vee C$.

The center of $P$ lies in $N'\cap M$, hence is finite dimensional, and it lies in $C$ since $C$ is maximal abelian. For any minimal central projection $p$ of $P$, put $N_p=Np$ and $P_p=Pp$. These are factors, and $x\mapsto xp$ identifies $N$ with $N_p$ preserving normalized traces. Splitting the right $N$-module $L^2(M)$ by right multiplication by these $p$ gives
\begin{equation}\label{eq:split}
       [M:N]=\sum_p\frac{[pMp:P_p]\,[P_p:N_p]}{\tau_M(p)} .
\end{equation}
Indeed left multiplication by $p$ cuts the right module $L^2(M)p$ by the fraction $\tau_M(p)$ of its dimension, since the normalized module trace restricts to the unique trace on the left copy of $M$. The resulting module is $L^2(pMp)$ up to rescaling its norm. Multiplicativity of the factor index gives \eqref{eq:split}.

Only $[P_p:N_p]$ could still depend on the phases. As $Bp$ is maximal abelian in $N_p$, the trace expectation onto $N_p$ sends $Cp$ into $Bp$ and agrees there with expectation onto $Bp$. Let $\mathcal D_j$ be the minimal projections of the length-$j$ diagonal. The Gram matrix over $N_p$ of $\{dp:d\in\mathcal D_j\}$ is diagonal, with entries $E_{Bp}(dp)$. The right modules generated by these families increase to a dense subspace of $L^2(P_p)$, since $N$ is generated by unitaries normalizing $C$ and thus $\Span(CN)$ is weakly dense in $P$. Consequently
\[
      [P_p:N_p]=\lim_{j\to\infty}\sum_{d\in\mathcal D_j}
                   \tau_{pMp}\bigl(\supp E_{Bp}(dp)\bigr).
\]
The right side depends only on $B,C,p$, all independent of the phases. This proves equality of the two indices. Rationality follows from \eqref{eq:field} for $w$.
\end{proof}

\begin{prop}\label{prop:integral}
In the notation of Proposition~\ref{prop:phases}, if $P=N\vee C$ is a factor, then $\Jc(u)$ is an integer. In particular this holds if $N'\cap M=\C\one$.
\end{prop}
\begin{proof}
We prove integrality separately for the two steps $N\subset P\subset M$.

For the lower step set
\[
          m_j=\sum_{d\in\mathcal D_j}\supp E_B(d)\in B .
\]
Viewed as a function in the abelian algebra $B$, $m_j$ counts the members of the partition with positive conditional measure. Refinement can only increase this count. By the proof of Proposition~\ref{prop:phases} with $p=1$, $\lim_j\tau_M(m_j)=[P:N]<\infty$. Therefore $m=\sup_j m_j$ is an almost everywhere finite integer-valued function. If $g$ is the image under $\lambda_u$ of a finite permutation, it normalizes $B$ and permutes $\mathcal D_j$ for all sufficiently large $j$, since $g$ is monomial at a finite level. Equivariance of $E_B$ gives $g m_j g^*=m_j$ for all such $j$. The spectral projections of $m$ commute with these $g$ and with $B$. They are central in $N$, so $m$ is constant. Its integer value is $[P:N]$.

For the upper step take all finite word permutations $z_1,z_2,\ldots$ in $M$, including the identity. For any unitary $z$ normalizing $C$, bimodularity over $C\subset P$ gives
\[
             z^*E_P(z)\in C'\cap M=C,\qquad E_P(z)=z d_z
\]
with $d_z$ a projection in $C$. Indeed applying $E_P$ again gives $d_z=d_z^2$, and an idempotent in $C$ is a projection. Let $e_P$ be the Jones projection and set $q_i=z_i e_P z_i^*$. Each $q_i$ commutes with $C$. In the basic construction we have
\[
             q_i q_j
               = z_i E_P(z_i^*z_j)e_Pz_j^*
               = (z_j d_{z_i^*z_j} z_j^*)q_j .
\]
The right side is self-adjoint, so the $q_i$ commute. Their join is $1$ because the span of $z_i C$ is dense in $L^2(M)$. The successive orthogonal differences have the form
\[
 q_j\prod_{i<j}(1-q_i)=f_j q_j,\qquad
 f_j=\prod_{i<j}(1-z_j d_{z_i^*z_j}z_j^*)\in C .
\]
Each $f_j$ is a projection. Taking the trace-preserving expectation from the basic construction onto $M$ and using $E_M(q_j)=[M:P]^{-1}1$ yields $\sum_j f_j=[M:P]1$. The left side counts projections pointwise in $C$, proving that $[M:P]$ is an integer. The result follows by multiplicativity. Finally $Z(P)\subset N'\cap M$, giving the last assertion.
\end{proof}

\begin{cor}\label{cor:galois}
Suppose the entries of $u$ lie in a cyclotomic field. If $\Jc(u)<4$, then $\Jc(u)\in\{1,2,3\}$. If $\Jc(u)$ is irrational, all its algebraic conjugates are real and at least $4$.
\end{cor}
\begin{proof}
Every automorphism $\sigma$ of the field commutes with complex conjugation. Thus $\sigma(u)$ is unitary. Applying $\sigma$ to the linear system \eqref{eq:linear} and to \eqref{eq:hformula} gives, by uniqueness,
\[
                        \sigma(\Jc(u))=\Jc(\sigma(u)).
\]
In particular every conjugate is a Jones index. By Jones's theorem \cite{Jones}, a value below four must be $4\cos^2\left(\frac{\pi}{a}\right)$ for an integer $a\ge3$. For $a\notin\{3,4,6\}$ take
\[
 j=\begin{cases}
       \frac{a-1}{2} & a\ \text{odd},\\[3pt]
       \frac{a}{2}-1   & a\equiv0\pmod 4,\\[3pt]
       \frac{a}{2}-2   & a\equiv2\pmod 4 .
    \end{cases}
\]
In each case $\gcd(j,a)=1$, so $4\cos^2\left(\frac{j\pi}{a}\right)$ is a conjugate. It lies strictly between $0$ and $2$, and is different from $1$ because $\frac{j}{a}\ne\frac{1}{3}$. This is impossible for a Jones index. Applying the argument to each conjugate proves the claim.
\end{proof}

\section{Reduction of core rationality to level two}\label{sec:reduce}

The spectral-pair examples are localized at level two. For the remaining rationality problem, allowing higher levels and reducible core inclusions does not enlarge the class of cases that must be tested, provided the number of generators may vary.

\begin{theorem}\label{thm:reduce}
For every localized endomorphism $\lambda_u$ there are level-two localized endomorphisms $\lambda_{w_i}$, each with irreducible core inclusion, and positive integers $a_i$ summing to $r=n^{\ell-1}$, such that
\[
                     \Jc(u)=\sum_i\frac{r}{a_i}\,\Jc(w_i).
\]
The unitaries $w_i$ may be taken in $\F_{a_i n^b}^2$ for one common integer $b\ge1$. Consequently, rationality of all core indices is equivalent to rationality for irreducible core inclusions at level two over all numbers of generators.
\end{theorem}

\begin{proof}
Use \eqref{eq:chain} for $\theta_u$ and put $D_0=N'\cap M$. Splitting off the first site gives an isomorphism of pairs
\[
           (M,N)\simeq(\Mat_n\sot M,\Mat_n\sot N).
\]
Let $\alpha$ be the endomorphism that corresponds to $x\mapsto1_n\otimes x$ under this identification. Since the relative commutant on the right is $1_n\otimes D_0$, $\alpha$ restricts to a trace-preserving automorphism of the finite-dimensional algebra $D_0$.

First we show $D_0\subset A$. Take a trace-orthonormal basis $x_1,\ldots,x_s$ of $D_0$. The elements $\alpha^j(x_l)$ form another such basis. The sum of squared norms of a linear map on an orthonormal basis is basis independent, so
\[
 \sum_l\|E_{B_j}x_l\|_2^2
     =\sum_l\|E_{B_j}\alpha^j(x_l)\|_2^2
     =\sum_l\|E_A x_l\|_2^2 .
\]
The last equality uses $B_j=F_j\otimes A$ in the splitting after $j$ sites. The left side tends to $s$, so $E_A$ fixes every $x_l$.

Choose $b$ so that $\alpha^b$ fixes the center of $D_0$ pointwise. On each matrix summand this automorphism is inner. Diagonalizing the implementing unitaries gives pairwise orthogonal minimal projections $p_i$ of $D_0$ with sum $1$ and $\alpha^b(p_i)=p_i$. Set $a_i=\rank_A p_i$, so that $\tau_M(p_i)=\frac{a_i}{r}$. In $B_b$ the fixed-point identity reads
\[
                        \theta_b(p_i)=1_{F_b}\otimes p_i .
\]
Using only stages numbered $0,b,2b,\ldots$ now identifies $Np_i\subset p_iMp_i$ with a stationary inclusion whose auxiliary algebra is $p_i A p_i\simeq\Mat_{a_i}$, whose site is $F_b$, and whose embedding is the restriction of $\theta_b$. It is irreducible because its relative commutant is $p_i D_0 p_i=\C p_i$.

To realize this corner at level two, tensor both sides with the same infinite tensor product of copies of $\Mat_{a_i}$, one copy per site. This preserves the index and irreducibility. The site now has size $k=a_i n^b$ and the auxiliary algebra has size $a_i$. Every unital embedding $\Mat_{a_i}\to\Mat_k\otimes\Mat_{a_i}$ is of the form $x\mapsto U(x\otimes1_k)U^*$ by multiplicity. Since $a_i$ divides $k$, the argument of Section~\ref{sec:realize}, with $m=\frac{k}{a_i}$, gives $w_i\in\F_k^2$ and
\[
                      \Jc(w_i)=[p_iMp_i:Np_i].
\]
Finally, the dimension calculation in \eqref{eq:split} only uses that the cutting projections commute with $N$ and sum orthogonally to $1$. Applied to the $p_i$, it gives the stated formula. All coefficients are rational, which proves the equivalence.
\end{proof}

Theorem~\ref{thm:arith} further allows one to restrict to algebraic entries. Indeed, an irrational index of an irreducible core inclusion at level two would itself be algebraic. The equations for $u,Q,h$ and the prescribed value of $r\tau_r(h^{-1})$ are semialgebraic over the real algebraic numbers. Irreducibility can be imposed in the same language. By the proof above $D_0\subset A$, and for $x\in A$ membership in $D_0$ is equivalent to
\[
               \theta_j(x)\in1_{F_j}\otimes A\quad(j\ge1).
\]
Only finitely many tests are needed. Put $D^{(0)}=A$ and $D^{(j+1)}=\{x\in A:\theta(x)\in1_n\otimes D^{(j)}\}$. These spaces decrease, equality persists once it holds, and their intersection is $D_0$. Thus $D^{(r^2)}=\C1$ expresses irreducibility by finite linear algebra. Transfer for real closed fields \cite{BCR} then gives an irreducible example at the same level and index with algebraic entries. Whether such an irrational core index occurs remains open here.

\section*{Declaration of generative AI use}
During the preparation of this work, the authors used generative AI tools
to improve the language and readability of the manuscript and to assist
with developing and checking mathematical arguments. The authors take full
responsibility for the accuracy and integrity of the manuscript.

\end{document}